\documentclass[12pt]{amsart}
\usepackage[margin=1.7cm]{geometry}

\RequirePackage{amsthm,amscd,comment,mathtools}

\usepackage{kantlipsum}
\usepackage[all]{xy}
\usepackage{mathabx}
\usepackage{mathrsfs}
\usepackage{amsmath}
\usepackage{amsfonts}
\usepackage{amssymb}
\usepackage{graphicx}
\usepackage{tikz-cd}
\usepackage[colorinlistoftodos]{todonotes}
\usepackage[pagebackref,breaklinks,colorlinks,linkcolor=red,anchorcolor=red,citecolor=blue]{hyperref}
\usepackage{booktabs}

\usepackage{enumitem}

\usepackage{verbatim}
\usepackage{rotating}

\calclayout

\numberwithin{equation}{section}

\theoremstyle{definition}

\newtheorem{definition}{Definition}[section]

\theoremstyle{plain}

\newtheorem{proposition}[definition]{Proposition}

\newtheorem{lemma}[definition]{Lemma}

\numberwithin{equation}{subsection}

\newtheorem{introtheorem}{Theorem}

\newtheorem*{introcorollary}{Corollary}
\title{Perfectoid Purity of Gorenstein Local Rings}
\author{Jiahong Yu}
\thanks{Research draft awaiting independent verification.}
\date{}
\hypersetup{
  pdftitle={Perfectoid Purity of Gorenstein Local Rings},
  pdfauthor={Jiahong Yu},
  pdfsubject={Perfectoid purity and lim-perfectoid purity},
  urlcolor=blue}
\newtheorem*{restateA}{Theorem~\ref{intro:A}}
\newtheorem*{restateB}{Theorem~\ref{intro:B}}
\newtheorem*{restateC}{Theorem~\ref{intro:C}}
\begin{document}

\begin{abstract}
Let \(R\) be a Noetherian Gorenstein local ring of residue characteristic
\(p>0\). We prove that perfectoid purity and lim-perfectoid purity
coincide if \(\dim R\le 3\). They also coincide in any dimension if
\(\operatorname{Spec}(\widehat R[1/p])\) is locally a set-theoretic
complete intersection. We construct a four-dimensional counterexample
in mixed characteristic \((0,3)\).
\end{abstract}

\maketitle
\tableofcontents

\section{Introduction}\label{sec:introduction}

In characteristic \(p>0\), the Frobenius map \(F\colon R\to F_*R\)
detects many properties of a Noetherian ring \(R\).
By Kunz's theorem, \(R\) is regular if and only if \(F\) is flat
\cite{kunz}. Requiring \(F\) to be pure gives the weaker notion of
\(F\)-purity. Equivalently, \(R\) is \(F\)-pure if the map to its
perfection \(R_{\mathrm{perf}}=\varinjlim_e F_*^eR\) is pure.
A local ring \((R,\mathfrak m)\) is \(F\)-injective if
\(H^i_{\mathfrak m}(R)\to H^i_{\mathfrak m}(R_{\mathrm{perf}})\)
is injective for every \(i\).

Every map from \(R\) to a perfect ring factors through \(R_{\mathrm{perf}}\).
Thus \(R\) is \(F\)-pure precisely when it admits a pure map to a perfect ring.
These descriptions suggest two analogues in mixed characteristic.

Let \(R\) be a Noetherian local ring of residue characteristic
\(p>0\). Write \(M_R=R_{\mathrm{perfd}}\) for its absolute perfectoidization.
Bhatt, Ma, Patakfalvi, Schwede, Tucker, Waldron,
and Witaszek call \(R\) \emph{lim-perfectoid pure} if
\(R\to M_R\) is pure in \(D(R)\).
They call \(R\) \emph{perfectoid pure} if \(R\to P\) is pure for
some perfectoid \(R\)-algebra \(P\) \cite[Definition~4.1]{pps}.
In characteristic \(p\), both reduce to \(F\)-purity
\cite[Remark~4.3]{pps}.

Perfectoid purity implies lim-perfectoid purity
\cite[Remark~4.2]{pps}. Does the converse hold?
Bhatt et al.\ prove it for local complete intersections
\cite[Corollary~4.26]{pps} and conjecture it in general
\cite[Conjecture~4.27]{pps}.
We study this question for Gorenstein local rings.

\subsection*{Main results}

\begin{introtheorem}\label{intro:A}
Let \((R,\mathfrak m,k)\) be a Noetherian Gorenstein local ring of
residue characteristic \(p>0\). If \(d=\dim R\le 3\), then \(R\) is
lim-perfectoid pure if and only if it is perfectoid pure.
\end{introtheorem}

\begin{introtheorem}\label{intro:B}
Let \((R,\mathfrak m,k)\) be a Noetherian Gorenstein local ring of
residue characteristic \(p>0\) and arbitrary dimension \(d\).
Fix a Cohen presentation of its \(\mathfrak m\)-adic completion
\[
  \widehat R=S/I,\qquad S=W[[X_1,\ldots,X_{N-1}]],\qquad
  N=\dim S,\qquad c=N-d.
\]
Here \(W\) is a Cohen ring of characteristic zero with residue
field \(k\). Let \(\mathfrak q\) range over the primes of \(S\)
with \(I\subseteq\mathfrak q\) and \(p\notin\mathfrak q\).
For each such prime, assume that some \(f_1,\ldots,f_c\in S_{\mathfrak q}\)
satisfy
\[
  \sqrt{I S_{\mathfrak q}}
  =\sqrt{(f_1,\ldots,f_c)S_{\mathfrak q}}.
\]
Then \(R\) is lim-perfectoid pure if and only if it is perfectoid pure.
\end{introtheorem}

\begin{introtheorem}\label{intro:C}
There exists a four-dimensional complete normal Gorenstein local
domain \(R_*\) of mixed characteristic \((0,3)\) with residue field
\(\mathbf F_3\). The map \(R_*\to (R_*)_{\mathrm{perfd}}\) admits
a left inverse in \(D(R_*)\). The map \(R_*\to P\) is not pure for
any perfectoid \(R_*\)-algebra \(P\).
\end{introtheorem}

\begin{introcorollary}
Among Noetherian Gorenstein local rings of positive residue
characteristic, the two notions first differ in dimension four.
\end{introcorollary}

\section{Perfectoidization and the \texorpdfstring{\(p\)}{p}-adic Riemann--Hilbert functor}
\label{sec:perfectoidization}

\begingroup
\renewcommand{\theequation}{\thesection.\arabic{equation}}

Let \((R,\mathfrak m,k)\) be a Noetherian Gorenstein local ring
of residue characteristic \(p>0\). Set \(d=\dim R\).
Write \(M_R=R_{\mathrm{perfd}}\) for its absolute perfectoidization.

The following conditions define an \emph{integral perfectoid ring}
\(P\) \cite[Section~2.1.2]{flat}.
\begin{enumerate}[label=(\roman*),nosep]
\item \(P\) is \(\varpi\)-adically complete for some \(\varpi\in P\)
      with \(\varpi^p\mid p\).
\item Frobenius on \(P/pP\) is surjective.
\item The Fontaine map \(\theta\colon W(P^\flat)\to P\) has
      principal kernel.
\end{enumerate}
Here \(P^\flat=\varprojlim_{x\mapsto x^p}P/pP\).
We allow \(p\)-torsion.

We follow \cite[Definition~4.1]{pps}.
For \emph{perfectoid purity}, we require a pure map \(R\to P\)
to an integral perfectoid ring.
This means injectivity of \(N\to N\otimes_R P\) for every
\(R\)-module \(N\).

For \emph{lim-perfectoid purity}, we require \(R\to M_R\) to be
pure in \(D(R)\). This map must be a filtered colimit of split
maps \(R\to M_i\). For complete \(R\), this is equivalent to a
splitting in \(D(R)\) \cite[Definition~2.4 and Lemma~2.9]{pps}.

By \cite[Proposition~3.14]{pps}, we have
\[
 M_R\simeq\mathbf R\!\varprojlim_{R\to P}P,\qquad
 R\longrightarrow M_R\xrightarrow{\operatorname{ev}_P}P.
\]
The limit runs over integral perfectoid \(R\)-algebras
and \(R\)-algebra maps. Each projection \(\operatorname{ev}_P\)
is an evaluation map. Thus perfectoid purity implies lim-perfectoid
purity \cite[Remark~4.2]{pps}. The converse holds for local complete
intersections \cite[Corollary~4.26]{pps}.

\subsection*{Only one class needs to be tested}
For \(N\in D(R)\), write
\(H^i_{\mathfrak m}(N)=H^i(\mathbf R\Gamma_{\mathfrak m}N)\).
The Gorenstein hypothesis gives
\[
 \mathbf R\Gamma_{\mathfrak m}R\simeq E_R(k)[-d],
 \qquad H^d_{\mathfrak m}(N)\simeq
 H^0\big(E_R(k)\otimes_R^{\mathbf L}N\big).
\]
For the second isomorphism, the bounded flat \v{C}ech complex gives
\(\mathbf R\Gamma_{\mathfrak m}N\simeq
(\mathbf R\Gamma_{\mathfrak m}R)\otimes_R^{\mathbf L}N\).
Choose
\[
 0\ne\eta\in\operatorname{Soc}H^d_{\mathfrak m}(R)
 = (0:_{E_R(k)}\mathfrak m).
\]
The socle is one-dimensional over \(k\) and meets every nonzero
submodule of \(E_R(k)\). Every nonzero kernel of a map out of \(E_R(k)\)
therefore contains \(\eta\).
Write \(\eta_M\) and \(\eta_P\) for its images in
\(H^d_{\mathfrak m}(M_R)\) and \(H^d_{\mathfrak m}(P)\), respectively.
By \cite[Lemma~4.4 and its proof]{pps},
\begin{equation}\label{eq:socle-test}
 \begin{aligned}
 R\text{ is lim-perfectoid pure}&\iff\eta_M\ne0,\\
 R\text{ is perfectoid pure}&\iff
     \eta_P\ne0\text{ for some perfectoid }R\text{-algebra }P.
 \end{aligned}
\end{equation}

We have \(H^i_{\mathfrak m}(R)=0\) for \(i\ne d\).
Thus \eqref{eq:socle-test} also tests both notions of injectivity.
\emph{Lim-perfectoid injectivity} means injectivity of
\(H^i_{\mathfrak m}(R)\to H^i_{\mathfrak m}(M_R)\) for all \(i\).
\emph{Perfectoid injectivity} requires a single perfectoid \(R\)-algebra
\(P\) with \(H^i_{\mathfrak m}(R)\to H^i_{\mathfrak m}(P)\)
injective for all \(i\).
Theorem~\ref{intro:C} therefore disproves both assertions of
\cite[Conjecture~4.27]{pps}.

\subsection*{An injectivity criterion for the evaluation map}
For Theorems~\ref{intro:A} and~\ref{intro:B}, we may pass to
the \(\mathfrak m\)-adic completion \cite[Lemmas~4.8 and~4.9]{pps}.
Then \(R\) is also \(p\)-adically complete.

First suppose \(p\) is nilpotent. Every perfectoid \(R\)-algebra
is reduced, hence a perfect \(\mathbf F_p\)-algebra.
Thus \((R/pR)^{\mathrm{perf}}\) is initial among perfectoid
\(R\)-algebras. We can take \(P=M_R=(R/pR)^{\mathrm{perf}}\).

Now assume \(p\) is not nilpotent. Then \(d\ge1\). Set
\[
 I_0=R[p^\infty],\qquad D=R/I_0.
\]
Choose a set-theoretic section \(\sigma\colon D\to R\) with
\(\sigma(p)=p\). We use it only to choose representatives.

For each \(\sigma(c)\) and each \(t\in I_0\), freely adjoin
compatible \(p\)-power roots. Keep the two index sets disjoint.
For each such element \(u\), use variables \(Z_n\), \(n\ge1\).
Impose only \(Z_1^p=u\) and \(Z_{n+1}^p=Z_n\).
Call the resulting \(R\)-algebra \(U\). Set
\[
 U_a=U^{\otimes_R(a+1)},\qquad
 P^a=\big(\widehat{U_a}_p\big)_{\mathrm{perfd}},\qquad
 J^a=\sqrt{pP^a}.
\]
The root equations are monic. Each finite stage is therefore free
over \(R\), with faithfully flat transition maps.
Thus every \(U_a\) is faithfully flat over \(R\).
Choose \(e\) with \(p^e R[p^\infty]=0\). Flatness gives
\(p^e U_a[p^\infty]=0\) for every \(a\).

The completion \(\widehat{U_a}_p\) is semiperfectoid.
Indeed, every \(r\in R\) has the form \(\sigma(c)+t\).
We have adjoined roots of both terms.
Use the first system of roots of \(\sigma(p)=p\) for the coefficients.
Start with a polynomial algebra over
\(\mathbf Z_p[p^{1/p^\infty}]^\wedge_p\).
Use one variable for each remaining system.
Adjoin all \(p\)-power roots of the variables and complete \(p\)-adically.
This perfectoid algebra surjects onto \(\widehat{U_a}_p\).
Thus \(P^a\) is a discrete perfectoid ring.
The map \(\widehat{U_a}_p\to P^a\) is universal among maps to
perfectoid rings
\cite[Corollary~7.3, Proposition~8.5, and Corollary~8.14]{prisms}.

The map \(\operatorname{Spf}\widehat U_p\to\operatorname{Spf}R\)
is an arc cover.
Take a \(p\)-adically complete rank-one valuation ring over \(R\).
Extend the valuation to an algebraic closure of its fraction field.
Choose the compatible roots there and complete \(p\)-adically as needed.
Flatness and bounded \(p\)-power torsion identify the completed
\v{C}ech nerve in degree \(a\) with \(\operatorname{Spf}\widehat{U_a}_p\).
Arc descent \cite[Proposition~3.15]{pps} gives
\[
 M_R\simeq\operatorname{Tot}(P^\bullet).
\]

The quotient \(P^a/J^a\) is a perfect \(\mathbf F_p\)-algebra.
Every perfect \(\mathbf F_p\)-algebra has unique \(p\)-power roots.
Thus every map from \(R/pR\) to such an algebra extends uniquely
to \(P^a/J^a\). We obtain a natural isomorphism of cosimplicial rings
\[
 P^\bullet/J^\bullet\simeq\operatorname{const}(F),\qquad
 F=(R/pR)^{\mathrm{perf}}.
\]

\begin{lemma}\label{lem:evaluation}
Let \(1\le r\le d\). Assume for all \(a\ge0\) that
\begin{equation}\label{eq:radical-vanishing}
 H^b_{\mathfrak m}(J^a)=0\qquad (b<r).
\end{equation}
Then the evaluation map
\(H^i_{\mathfrak m}(M_R)\to H^i_{\mathfrak m}(P^0)\)
is injective for \(i\le r\).
\end{lemma}

\begin{proof}
Tensor the cochain complex of \(P^\bullet\) with the bounded flat
\v{C}ech complex for \(\mathfrak m\). This gives a first-quadrant
spectral sequence
\begin{equation}\label{eq:arc-spectral-sequence}
 E_1^{a,b}=H^b_{\mathfrak m}(P^a)
 \ \Longrightarrow\ H^{a+b}_{\mathfrak m}(M_R).
\end{equation}
Each diagonal is finite. The projection
\(\operatorname{Tot}(P^\bullet)\to P^0\) induces the edge map.
This is evaluation at \(P^0\).

Fix \(b<r\). By \eqref{eq:radical-vanishing},
\(H^b_{\mathfrak m}(P^\bullet)\) embeds in the constant cosimplicial
module \(H^b_{\mathfrak m}(F)\). There are maps in both directions
between \([0]\) and \([a]\). Each acts as the identity on the
ambient module. The two inclusions give the same submodule in
every degree. This constancy gives
\[
 E_2^{a,b}=0\qquad (a>0,\ b<r).
\]
In total degree \(i\le r\), every term with \(a>0\) has \(b<r\).
Only the zeroth column remains. No differential enters it.
Thus the edge map factors as
\[
 H^i_{\mathfrak m}(M_R)\xrightarrow{\sim}E_\infty^{0,i}
 \hookrightarrow E_1^{0,i}=H^i_{\mathfrak m}(P^0).\qedhere
\]
\end{proof}

\subsection*{Reduction modulo \(p\)}
Choose compatible \(p\)-power roots of \(p\) and set
\[
 O=\mathbf Z_p[p^{1/p^\infty}]^\wedge_p,\qquad
 K=O[1/p],\qquad \mathfrak b=\mathfrak m_O.
\]
The ring \(O\) is the valuation ring of the perfectoid field \(K\).
Its maximal ideal \(\mathfrak b=\bigcup_{n\ge0}p^{1/p^n}O\) is flat
and idempotent. An \(O\)-module \(N\) is \emph{almost zero} if
\(\mathfrak bN=0\). Equivalently, \(\mathfrak b\otimes_O N=0\).
One direction uses \(\mathfrak b^2=\mathfrak b\).
The converse uses the multiplication map.

Fix \(a\ge0\). For each \(c\in D\), freely adjoin \(a+1\) systems
of compatible \(p\)-power roots. Call the resulting algebra \(U_a(D)\).
Its variables \(Z_{c,i,b}\), \(0\le i\le a\), \(b\ge1\), satisfy
\[
 Z_{c,i,1}^p=c,\qquad Z_{c,i,b+1}^p=Z_{c,i,b}.
\]
As before, the finite stages are free with faithfully flat
transition maps. Hence \(U_a(D)\) is faithfully flat over \(D\).
Set
\[
 T^a=\big(\widehat{U_a(D)}_p\big)_{\mathrm{perfd}}.
\]
The system \((c,i)=(p,0)\) defines the \(O\)-algebra structure.
Use the remaining systems for the variables as above.
The resulting map to \(\widehat{U_a(D)}_p\) is surjective modulo
\(p\), hence surjective by completeness.
Thus \(\widehat{U_a(D)}_p\) is semiperfectoid and \(T^a\) is discrete.

The ring \(U_a(D)\) is \(p\)-torsion-free.
Consider its \(p\)-root closure in \(U_a(D)[1/p]\).
Ishizuka identifies \(T^a\) with the \(p\)-adic completion of this
closure \cite[Theorem~1.3]{ishi}. Thus \(T^a\) is \(p\)-torsion-free.

The universal property gives
\begin{equation}\label{eq:torsion-free-quotient}
 P^a/P^a[p^\infty]\simeq T^a.
\end{equation}
Indeed, the quotient on the left is perfectoid
\cite[Section~2.1.3]{flat}.
Any map to a \(p\)-torsion-free perfectoid ring kills \(I_0\).
The target is reduced. Thus all the roots adjoined for
elements of \(I_0\) also map to zero. Only the \(a+1\) systems of roots for each \(c\in D\)
remain. Both sides therefore have the same universal property.

The quotient map in \eqref{eq:torsion-free-quotient} induces
\begin{equation}\label{eq:radical-identification}
 J^a\xrightarrow{\ \sim\ }\sqrt{pT^a}=\mathfrak b T^a.
\end{equation}
For injectivity, take \(z\in\sqrt{pP^a}\cap P^a[p^\infty]\).
Write \(z^n=py\) and choose \(\ell\) with \(p^\ell z=0\).
Then \(z^{n\ell+1}=0\). Reducedness of \(P^a\) gives \(z=0\).

Clearly \(\mathfrak bT^a\subseteq\sqrt{pT^a}\).
Conversely, take \(z\in\sqrt{pT^a}\).
Choose \(m\) with \(z^{p^m}\in pT^a\).
Then \((z/p^{1/p^m})^{p^m}\in T^a\).
By \(p\)-integral closedness, \(z/p^{1/p^m}\in T^a\)
\cite[Section~2.1.7]{flat}. Thus \(z\in\mathfrak bT^a\).
The chosen roots of \(p\) lift to \(J^a\).
This proves surjectivity.

The \(O\)-module \(T^a\) is torsion-free, hence flat.
Therefore \(J^a\simeq\mathfrak b\otimes_O T^a\).
We choose the first system of roots separately for each \(a\).
The cosimplicial maps need not preserve it.

\begin{lemma}\label{lem:mod-p}
Let \(1\le r\le d\). Assume for all \(a\ge0\) that
\begin{equation}\label{eq:almost-vanishing}
 \mathfrak b\otimes_O H^i_{\mathfrak m}(T^a/p)=0
             \qquad (i<r-1).
\end{equation}
Then \eqref{eq:radical-vanishing} holds.
\end{lemma}

\begin{proof}
Flatness of \(\mathfrak b\) over \(O\) and the finite \v{C}ech
complex give
\[
 H^i_{\mathfrak m}(J^a/pJ^a)
 \simeq \mathfrak b\otimes_O H^i_{\mathfrak m}(T^a/p)=0
 \qquad (i<r-1).
\]
The module \(J^a\) has no \(p\)-torsion. Thus the sequence
\[
 0\to J^a\xrightarrow{p}J^a\to J^a/pJ^a\to0
\]
is exact. For \(b<r\), multiplication by \(p\) on
\(H^b_{\mathfrak m}(J^a)\) is therefore injective.
Each element is \(\mathfrak m\)-power torsion, hence \(p\)-power torsion.
Hence \(H^b_{\mathfrak m}(J^a)=0\) for \(b<r\).
\end{proof}

\subsection*{The \(p\)-adic Riemann--Hilbert functor}
Let \(Y\) be of finite type over a field of characteristic zero.
For \(x\in Y\), put \(s(x)=\dim\overline{\{x\}}\).
Let \(\bar x\) be a geometric point over \(x\).
For a bounded constructible \'etale complex \(\mathcal F\) of
\(\mathbf F_p\)-modules, set
\[
 C_{\bar x}(\mathcal F)=
 \mathbf R\Gamma_x\bigl(\operatorname{Spec}\mathcal O^{\mathrm{sh}}_{Y,\bar x},
                         \mathcal F\bigr).
\]
The support is the closed point of the strict localization
\cite[Remark~3.8]{test}.
We use \(D^{\ge b}\) for vanishing of ordinary cohomology below degree \(b\).

Let \(B\) be a flat \(\mathbf Z_p\)-algebra of finite type.
Put \(X_0=\operatorname{Spec}B[1/p]\) and set
\[
 B_O=(B\otimes_{\mathbf Z_p}O)^\wedge_p,\qquad
 N_B=(B_O)_{\mathrm{perfd}}\otimes_{\mathbf Z_p}^{\mathbf L}\mathbf F_p.
\]
Write \(\mathfrak X=\operatorname{Spec}(B\otimes_{\mathbf Z_p}O)\)
and \(X=\mathfrak X_K\).
Let \(\widehat{\mathfrak X}\) be the \(p\)-adic completion of \(\mathfrak X\).
By \cite[Notation~4.1 and Theorem~4.2]{test}, we have an exact functor
\[
 \mathrm{RH}\colon D_{p\text{-comp}}(X,\mathbf Z_p)
        \longrightarrow D_{\mathrm{qcoh}}(\widehat{\mathfrak X})^{\mathrm a}.
\]
The superscript \(\mathrm a\) denotes the almost category for \(\mathfrak b\).
We use three properties of this functor.

First, on this affine model, \(\mathrm{RH}(\mathbf Z_p)\)
corresponds to \((B_O)_{\mathrm{perfd}}^{\mathrm a}\)
\cite[Theorem~4.2(b)]{test}. Taking the cofiber of multiplication
by \(p\) identifies \(\mathrm{RH}(\mathbf F_p)\) with \(N_B^{\mathrm a}\).

Second, \(\mathrm{RH}\) commutes with restriction to open subschemes
of the model \cite[Theorem~4.2(c)]{test}.
On principal opens, perfectoidization commutes with \(p\)-adically
completed localization \cite[Proposition~3.18]{pps}.

Third, \(\mathrm{RH}\) transfers pointwise lower bounds to the special
fiber. Fix \(b\in\mathbf Z\). Suppose \(\mathcal F\) on \(X\) satisfies
\begin{equation}\label{eq:point-bound}
 C_{\bar x}(\mathcal F)\in D^{\ge b-s(x)}
 \qquad\text{for every geometric point }\bar x.
\end{equation}
Then each point \(z\) of the special fiber satisfies
\begin{equation}\label{eq:special-bound}
 \mathbf R\Gamma_z\bigl(\mathrm{RH}(\mathcal F)_z\bigr)
 \in D^{\ge b-s(z)}\qquad\text{in the almost category}.
\end{equation}
Here \(s(z)\) is the dimension of the closure of \(z\) in the special fiber.
We take support at the closed point after localization at \(z\).

To check the shift, view \(\mathcal F\) as a \(\mathbf Z_p\)-complex.
Multiplication by \(p\) is zero, so
\(\mathbf R\Gamma_{(p)}\mathcal F\simeq\mathcal F\).
By \eqref{eq:point-bound}, the costalks of \(\mathcal F[b-1]\)
vanish below \(1-s(x)\). This is the source condition in
\cite[Theorem~3.28(b)(i)]{test}.
Theorems~4.2(f) and~3.14(b)(i) of \cite{test} give the target
bound \(1-s(z)\). The image is still killed by \(p\).
Shifting back gives \eqref{eq:special-bound}.

\begin{lemma}[Finite type estimate]\label{lem:finite-type}
Let \(I'\subseteq B\) be a finitely generated ideal.
Assume \(\dim V(p,I')\le t\). Fix an integer \(\ell\ge0\).
At every geometric point \(\bar x\) of \(X_0\), assume
\begin{equation}\label{eq:finite-bound}
 C_{\bar x}(\mathbf F_p)
 \in D^{\ge\min\{\ell,\,t+\ell-s(x)\}}.
\end{equation}
Then \(\mathfrak b\otimes_O H^i_{I'}(N_B)=0\) for \(i<\ell\).
\end{lemma}

\begin{proof}
Fix \(z\in V(p,I')\). Put \(s=s(z)\le t\) and \(b=s+\ell\).
We seek \eqref{eq:point-bound} over a neighborhood of \(z\).
For \(s(x)\ge s\), the estimate \eqref{eq:finite-bound} already suffices on \(X_0\).
We use a finite stratification to treat the other points.

Stratify \(X_0\) by smooth irreducible locally closed subschemes \(Y\).
Write \(i_Y\colon Y\hookrightarrow X_0\) for the inclusion.
Choose the strata with all cohomology sheaves of
\(i_Y^!\mathbf F_p\) locally constant.
Indeed, \(i_Y^!\) preserves constructibility \cite[Remark~3.11(a)]{test}.
Start with disjoint dense smooth opens in the reduced components.
Shrink them to ensure local constancy.
Noetherian induction on the complement gives the stratification.

These choices work over \(\mathbf Q_p\).
The complexes \(i_Y^!\mathbf F_p\) commute with extension to \(K\).
For a closed immersion this follows from the localization triangle
and smooth base change. Open restriction commutes with base change as well.
Here \(K\) is a filtered colimit of smooth \(\mathbf Q_p\)-algebras.
Thus the assertion follows by continuity.

Consider a stratum of dimension \(m<s\).
Its reduced closure in \(\operatorname{Spec} B\) is flat over \(\mathbf Z_p\).
The special fiber has dimension at most \(m\) by the dimension formula.
It cannot contain \(z\).
Remove these finitely many closures and take a principal neighborhood of \(z\).
Every remaining stratum has dimension \(m\ge s\).

Let \(\xi\) be the generic point of such a stratum \(Y\).
In the strict localization at \(\bar\xi\), the stratum consists of the closed point.
Thus
\[
 (i_Y^!\mathbf F_p)_{\bar\xi}\simeq C_{\bar\xi}(\mathbf F_p)
     \in D^{\ge s+\ell-m}.
\]
The bound follows from \eqref{eq:finite-bound} and \(s\le t\).
Local constancy extends it to \(Y\), and then to \(Y_K\).
Each component of \(Y_K\) is smooth of dimension \(m\).

Take \(x\in Y_K\). Its codimension in the stratum is \(m-s(x)\).
Purity raises the lower bound by \(2(m-s(x))\)
\cite[Exp.~XVI, Th\'eor\`eme~3.7]{sga4iii}.
Indeed, near \(x\) its reduced closure is smooth.
Apply purity there to each locally constant cohomology sheaf.
Composition with \(i_Y^!\) computes the costalk on \(X\).
We get
\[
 C_{\bar x}(\mathbf F_p)\in
 D^{\ge s+\ell-m+2(m-s(x))}
 \subseteq D^{\ge s+\ell-s(x)}.
\]
Open restriction and \eqref{eq:special-bound} now give the lower
bound \(b-s(z)=\ell\) at \(z\), up to almost isomorphism.

It remains to pass from points to the closed set.
Tensor with the flat idempotent ideal \(\mathfrak b\) and set
\[
 Q=\mathbf R\Gamma_{I'}(\mathfrak b\otimes_O N_B).
\]
Perfectoidization has no negative cohomology \cite[Proposition~3.15]{pps}.
Derived reduction modulo \(p\) lowers this bound by at most one.
Thus \(Q\) is bounded below. Its cohomology is supported on \(V(p,I')\).
The residue field of \(O\) is \(\mathbf F_p\).
Also, the kernel of \(O/p\to\mathbf F_p\) is nil.
Hence \(\operatorname{Spec}(B_O/p)\) has the underlying space of
\(\operatorname{Spec}(B/p)\). This space is Noetherian and finite-dimensional.

Suppose \(H^i(Q)\ne0\) for some \(i<\ell\).
Take the least such \(i\).
Choose a prime \(z\) minimal under inclusion in \(\operatorname{Supp}H^i(Q)\).
Such a prime exists by finite dimensionality.
Then \(H^i(Q)_z\ne0\). Its only point of support is the closed point.
A finitely generated ideal defines this point up to radical.
Each element of the module is killed by a power of this ideal.
The local cohomology spectral sequence in degree \(i\) gives
\[
 H^i\mathbf R\Gamma_z(Q_z)
 \simeq H^0_z\bigl(H^i(Q)_z\bigr)=H^i(Q)_z\ne0.
\]
The support at \(z\) lies in \(V(I')\).
Thus taking support in \(I'\) first has no effect here.
The finite \v{C}ech complex commutes with tensoring by \(\mathfrak b\).
The pointwise bound at \(z\) therefore forces the left side to vanish.
This contradiction proves the lemma.
\end{proof}

\subsection*{Passage to complete rings}
In the next two sections we write \(D=R/R[p^\infty]\) as a filtered
colimit of flat \(\mathbf Z_p\)-algebras \(B_\lambda\) of finite type.
Let \(x_1,\ldots,x_v\in D\) come from compatible elements
\(X_1,\ldots,X_v\) at these stages.
Assume
\[
 \sqrt{(p,x_1,\ldots,x_v)D}=\sqrt{\mathfrak mD}.
\]

Fix \(a\ge0\).
Reserve the system \((p,0)\) in \(U_a(D)\) for the coefficient ring \(O\).
Put
\[
 \Lambda_a=(D\times\{0,\ldots,a\})\setminus\{(p,0)\},
 \qquad O_0=\mathbf Z_p[p^{1/p^\infty}].
\]
Let \(A'_a\) be the free root extension of \(D\) indexed by \(\Lambda_a\).
For \(p\) itself, this leaves only the systems \(1\le i\le a\).
The polynomials \(T^{p^m}-p\) are Eisenstein over \(\mathbf Z_p\).
Thus the omitted system gives \(O_0\), and
\(U_a(D)\simeq A'_a\otimes_{\mathbf Z_p}O_0\).
The equalities \(O_0/p^m\simeq O/p^m\) give
\[
 \widehat{U_a(D)}_p\simeq\bigl(A'_a\otimes_{\mathbf Z_p}O\bigr)^\wedge_p.
\]

Index the stages by a directed set.
For each \(c\in D\), fix a representative at some stage.
Write \(c_\lambda\) for its later images and take \(p_\lambda=p\).
Choose a finite subset \(E\subset\Lambda_a\) and levels
\(\nu\colon E\to\mathbf Z_{\ge1}\).
Choose \(\lambda\) large enough for these representatives. Set
\[
 B'=B'_{\lambda,E,\nu}
  =\frac{B_\lambda[Z_{c,i}\mid(c,i)\in E]}
         {(Z_{c,i}^{p^{\nu(c,i)}}-c_\lambda\mid(c,i)\in E)}.
\]
Allow \(\lambda\), \(E\), and the levels to increase.
For \(\nu'\ge\nu\), the transition sends \(Z_{c,i}\) to
\(Z_{c,i}^{p^{\nu'(c,i)-\nu(c,i)}}\) at the new stage.
The filtered colimit is \(A'_a\).

Each \(B'\) is finite free over \(B_\lambda\) by monicity.
Thus \(B'\otimes_{\mathbf Z_p}O\) and the colimit are \(p\)-torsion-free.
Their ordinary and derived \(p\)-adic completions agree.
In the derived \(p\)-complete category, the completed stages
\((B'\otimes_{\mathbf Z_p}O)^\wedge_p\) have colimit \(\widehat{U_a(D)}_p\).
Perfectoidization over \(O\) preserves this colimit
\cite[proof of Proposition~8.5]{prisms}.
The ring \(T^a\) has no \(p\)-torsion.
Derived reduction modulo \(p\) therefore gives
\begin{equation}\label{eq:root-colimit}
 T^a/p\simeq\varinjlim_{(\lambda,E,\nu)} N_{B'_{\lambda,E,\nu}}.
\end{equation}

Put \(I'=(X_1,\ldots,X_v)B'\).
Suppose Lemma~\ref{lem:finite-type} applies to every \(B'\)
at all sufficiently late stages. Use the same \(\ell\) for all
\(a,\lambda,E,\nu\). The bound \(t\) may vary.
Modulo \(p\), the \v{C}ech complex on \(X_1,\ldots,X_v\)
computes the required local cohomology.
It commutes with filtered colimits.
Thus \eqref{eq:root-colimit} gives \eqref{eq:almost-vanishing}
for \(r=\ell+1\).

\endgroup

\section{Equivalence in dimension at most three}\label{sec:low-dim}
\begingroup
\renewcommand{\theequation}{\thesection.\arabic{equation}}

We keep the notation of Section~\ref{sec:perfectoidization}.

\begin{restateA}[Dimension condition]
Assume \(d\le3\). Then \(R\) is lim-perfectoid pure if and only if
it is perfectoid pure.
\end{restateA}

We prove a stronger statement that also applies in dimension four.
After completion, take \(P^0\) as in Section~\ref{sec:perfectoidization}.
If \(p\) is nilpotent, take \(P^0=M_R\).
We claim that evaluation induces an injection
\begin{equation}\label{eq:low-evaluation}
 H^i_{\mathfrak m}(M_R)\hookrightarrow H^i_{\mathfrak m}(P^0)
 \qquad (i\le\min\{d,3\}).
\end{equation}

\begin{lemma}[Connectedness of the punctured spectrum]\label{lem:connectedness}
Let \(Y\) be of finite type over a field of characteristic zero.
Assume \(Y\) has pure dimension \(n\) and satisfies \((S_2)\).
For a geometric point \(\bar x\) over \(x\), set \(c=n-s(x)\).
Then
\begin{equation}\label{eq:s2-bound}
 C_{\bar x}(\mathbf F_p)\in D^{\ge\min\{2,c\}}.
\end{equation}
\end{lemma}

\begin{proof}
Put \(A=\mathcal O^{\mathrm{sh}}_{Y,\bar x}\) and
\(T=\operatorname{Spec}A\). Then \(\dim T=c\).
The case \(c=0\) is immediate.
For \(c\ge1\), the punctured spectrum \(T^\times\) is nonempty.
Thus constant sections restrict injectively to \(T^\times\).

For \(c\ge2\), condition \((S_2)\) gives
\(\operatorname{depth}\mathcal O_{Y,x}\ge2\).
Strict henselization preserves regular sequences.
Thus \(H^0_x(T,\mathcal O_T)=H^1_x(T,\mathcal O_T)=0\).
Hence \(\Gamma(T^\times,\mathcal O_T)=A\).
Since \(A\) is local, it has no nontrivial idempotents.
Thus \(T^\times\) is connected.

Restriction on constant sections is now an isomorphism.
Since \(T\) is strictly henselian, every finite \'etale torsor
over \(T\) has a section.
Thus \(H^1_{\mathrm{\acute et}}(T,\mathbf F_p)=0\).
The localization sequence gives \eqref{eq:s2-bound}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{intro:A}]
By Section~\ref{sec:perfectoidization}, assume \(R\) is complete
and \(p\) is not nilpotent. Set \(h=d-1\).
The ring \(D=R/R[p^\infty]\) is \(p\)-torsion-free and
\(D[1/p]=R[1/p]\).
Thus \(\operatorname{Spec}D\) is the scheme-theoretic closure of
\(\operatorname{Spec}R[1/p]\) in \(\operatorname{Spec}R\).
Its minimal primes correspond to those of \(R\) avoiding \(p\).
Since \(R\) is complete and Gorenstein, it is equidimensional and catenary.
Hence \(D\) is equidimensional of dimension \(d\) and \(\dim D/pD=h\).

Let \(W\) be a Cohen ring of characteristic zero with residue field \(k\).
The Cohen structure theorem gives a map \(W\to R\).
Lift a system of parameters of \(D/pD\) to \(x_1,\ldots,x_h\in\mathfrak m\).
Consider the map
\[
 S=W[[X_1,\ldots,X_h]]\longrightarrow D,\qquad X_i\longmapsto x_i.
\]
The ideal \((p,x_1,\ldots,x_h)D\) is \(\mathfrak mD\)-primary.
Lift a finite \(k\)-basis of the quotient to \(D\).
By completeness, these lifts generate \(D\) over \(S\).
For every minimal prime \(\mathfrak p\) of \(D\),
\(\dim D/\mathfrak p=d=\dim S\).
Thus \(S\to D/\mathfrak p\) is injective, as is \(S\to D\).

We claim that \(D[1/p]\) is finite locally free over \(S[1/p]\).
Fix a prime \(\mathfrak q\subset S\) avoiding \(p\).
Let \(\mathfrak Q\) be a prime of \(D\) over \(\mathfrak q\).
For each minimal prime \(\mathfrak p\subseteq\mathfrak Q\),
the extension \(S\subseteq D/\mathfrak p\) is integral.
Since \(S\) is normal, going down and incomparability give
\[
 \dim D_{\mathfrak Q}=\dim S_{\mathfrak q}.
\]
Also, \(\sqrt{\mathfrak q D_{\mathfrak Q}}=\mathfrak Q D_{\mathfrak Q}\).
A regular system of parameters of \(S_{\mathfrak q}\) therefore
gives a system of parameters of \(D_{\mathfrak Q}\).
As a localization of \(R[1/p]\), the ring \(D_{\mathfrak Q}\) is
Cohen--Macaulay. These parameters form a regular sequence there.

This holds at every maximal ideal of \(D\otimes_S S_{\mathfrak q}\).
Hence \(D\otimes_S S_{\mathfrak q}\) is maximal Cohen--Macaulay
over \(S_{\mathfrak q}\). It is free since \(S_{\mathfrak q}\) is regular.

To approximate \(S\) by smooth algebras, consider the map
\[
 \mathbf Z_p[X_1,\ldots,X_h]\longrightarrow S.
\]
This map is regular. Indeed, \(\mathbf Z_p\to W\) is flat.
Its fibers are extensions of the perfect fields \(\mathbf Q_p\) and
\(\mathbf F_p\). Hence they are geometrically regular.
The field \(k\) need not be perfect.
Adjoin the variables and localize at \((p,X_1,\ldots,X_h)\).
The resulting ring is excellent, so its completion map is regular.

By Popescu's theorem \cite[Tag~07GC]{stacks}, write
\(S=\varinjlim_\lambda S_\lambda\) with \(S_\lambda\) smooth over
\(\mathbf Z_p[X_1,\ldots,X_h]\).
The finite \(S\)-algebra \(D\) descends to some \(S_\lambda\).
Its module presentation, product, and unit use finitely many
coefficients and relations.
Over \(S[1/p]\), the module \(D[1/p]\) is a summand of a finite free module.
The splitting maps and their identities also descend to some stage.
Thus the descended algebra is finite locally free after inverting \(p\).

At each later stage, let \(B_\lambda\) be the base change modulo
\(p\)-power torsion. The generic fiber is unchanged.
The colimit is still \(D\) since \(D\) is \(p\)-torsion-free. Thus
\[
 D=\varinjlim_\lambda B_\lambda,\qquad
 B_\lambda\text{ is flat over }\mathbf Z_p
 \text{ and finite over }S_\lambda.
\]

Work on a connected component of \(\operatorname{Spec}S_\lambda\).
Let \(t\) be its relative dimension over \(\mathbf Z_p[X_1,\ldots,X_h]\).
Put \(n=h+t\). We may omit components with empty generic fiber.
Take any root extension \(B'\) in \eqref{eq:root-colimit}.
It is finite free over \(B_\lambda\).
Hence \(B'[1/p]\) is finite locally free over \(S_\lambda[1/p]\).
This base is smooth of pure dimension \(n\) over \(\mathbf Q_p\).
Thus \(\operatorname{Spec}B'[1/p]\) is Cohen--Macaulay of pure
dimension \(n\). In particular, it satisfies \((S_2)\).

Put
\[
 \ell=\min\{2,h\},\qquad I'=(X_1,\ldots,X_h)B'.
\]
The closed set \(V(p,I')\) maps finitely to the fiber over the
origin in characteristic \(p\). Hence \(\dim V(p,I')\le t\).
Apply Lemma~\ref{lem:connectedness}. Since \(n=h+t\), its bound satisfies
\[
 \min\{2,n-s(x)\}\ge\min\{\ell,t+\ell-s(x)\}.
\]
Lemma~\ref{lem:finite-type} applies to every \(B'\) with this same \(\ell\).
Equation~\eqref{eq:root-colimit} gives \eqref{eq:almost-vanishing} for
\[
 r=1+\ell=1+\min\{2,d-1\}=\min\{d,3\}.
\]
Lemmas~\ref{lem:mod-p} and~\ref{lem:evaluation} now give
\eqref{eq:low-evaluation}.
For \(d\le3\), evaluation is injective in degree \(d\).
The result follows from \eqref{eq:socle-test}.
\end{proof}

Now let \(d=4\) and assume \(p\) is not nilpotent.
In \eqref{eq:arc-spectral-sequence}, the preceding proof gives
\(E_2^{a,b}=0\) for \(a>0\) and \(b<3\).
In total degree four, only \(E_2^{1,3}\) can contribute for \(a>0\).
No higher differential enters this term.
All outgoing higher differentials have zero target.
Thus \(E_\infty^{1,3}=E_2^{1,3}\).
The filtration on the abutment gives
\begin{equation}\label{eq:kernel-four}
 \ker\!\left[H^4_{\mathfrak m}(M_R)\to H^4_{\mathfrak m}(P^0)\right]
 \simeq H^1\!\left(H^3_{\mathfrak m}(P^\bullet)\right).
\end{equation}
The differential on the right is the alternating sum of the coface maps.
In the example of Section~\ref{sec:example}, the kernel contains
the nonzero class \(\eta_M\).

\endgroup

\section{Local equations on the generic fiber in arbitrary dimension}
\label{sec:equations}
\begingroup
\renewcommand{\theequation}{\thesection.\arabic{equation}}

\begin{restateB}[Generic fiber condition]
Let \(d\) be arbitrary. Fix a Cohen presentation
\[
 \widehat R=S/I,\qquad S=W[[X_1,\ldots,X_{N-1}]],\qquad
 N=\dim S,\qquad c=N-d.
\]
Here \(W\) is a Cohen ring of characteristic zero with residue field \(k\).
Let \(\mathfrak q\) range over the primes of \(S\)
with \(I\subseteq\mathfrak q\) and \(p\notin\mathfrak q\).
For each such prime, assume that some \(f_1,\ldots,f_c\in S_{\mathfrak q}\)
satisfy
\begin{equation}\label{eq:set-theoretic}
 \sqrt{I S_{\mathfrak q}}
   =\sqrt{(f_1,\ldots,f_c)S_{\mathfrak q}}.
\end{equation}
Then \(R\) is lim-perfectoid pure if and only if it is perfectoid pure.
\end{restateB}

Since \(\widehat R\) is complete and Gorenstein, it is equidimensional.
Every minimal prime of \(I\) has height \(c\).
Hence \(\operatorname{ht}(I S_{\mathfrak q})=c\).
The equations in \eqref{eq:set-theoretic} may vary with \(\mathfrak q\).
In particular, it suffices that \(\widehat R[1/p]\) be locally a complete
intersection. In that case, a regular sequence of length \(c\)
generates \(I S_{\mathfrak q}\).
We impose no condition on the equations of the special fiber.

\begin{lemma}[Adding one equation at a time]\label{lem:equations}
Let \(Y\) be smooth of pure dimension \(b\) over a field of
characteristic zero. Let \(Z\subseteq Y\) be a closed subscheme.
Suppose at most \(c\) equations cut out \(Z\) locally as a set.
Then every geometric point \(\bar x\) of \(Z\) satisfies
\begin{equation}\label{eq:equation-costalk}
 C_{\bar x}(\mathbf F_{p,Z})\in D^{\ge b-c-s(x)}.
\end{equation}
\end{lemma}

\begin{proof}
By purity, \(C_{\bar x}(\mathbf F_p)\) on \(Y\) is concentrated
in degree \(2(b-s(x))\) \cite[Exp.~XVI, Th\'eor\`eme~3.7]{sga4iii}.
This gives \eqref{eq:point-bound} with parameter \(b\).

Let \(Y'\) be of finite type over the same field.
Let \(i\colon Z'\hookrightarrow Y'\) be the zero locus of one function.
The complementary open immersion \(j\) is affine.
Suppose a bounded constructible complex \(K'\) on \(Y'\) satisfies
\eqref{eq:point-bound} with parameter \(b'\).
Then the costalks of \(K'[b']\) vanish below \(-s(x)\).
This is the lower bound for the perverse \(t\)-structure.
Open restriction preserves it.
By Artin vanishing, \(j_!\) is perverse \(t\)-exact
\cite[Remark~3.11(g),(h)]{test}.
See also \cite[proof of Lemma~11.2.17 and footnote~51]{bhattnotes}.
Thus \(j_!j^*K'\) satisfies the same bound as \(K'\).

Apply \(C_{\bar x}\) to the localization triangle
\[
 j_!j^*K'\longrightarrow K'\longrightarrow i_*i^*K'\longrightarrow (j_!j^*K')[1].
\]
The long exact sequence gives the bound \(b'-1-s(x)\) for the third term.
On \(Z'\), this is the costalk bound for \(i^*K'\).
Each equation thus lowers the bound by at most one.
Iteration gives \eqref{eq:equation-costalk}.
Set-theoretic equations suffice since reduction preserves the
\'etale site and the dimensions of point closures.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{intro:B}]
By Section~\ref{sec:perfectoidization}, assume \(R\) is complete
and \(p\) is not nilpotent.
Use the presentation \(R=S/I\) of Theorem~\ref{intro:B}.
Put \(I_D=\ker(S\to D)\).
Since \(I_D[1/p]=I[1/p]\), condition \eqref{eq:set-theoretic}
also holds for \(I_D\).

The map \(\mathbf Z_p[X_1,\ldots,X_{N-1}]\to S\) is regular
by the argument in Section~\ref{sec:low-dim}.
By Popescu's theorem \cite[Tag~07GC]{stacks}, write
\(S=\varinjlim_\lambda S_\lambda\) with \(S_\lambda\) smooth over
this polynomial ring.
Descend a finite generating set of \(I_D\) to one stage.
Let \(I_\lambda\) be the ideal it generates at each later stage.
Let \(B_\lambda\) be \(S_\lambda/I_\lambda\) modulo its \(p\)-power torsion.
Then \(B_\lambda\) is flat over \(\mathbf Z_p\) and
\(D=\varinjlim_\lambda B_\lambda\).

Condition \eqref{eq:set-theoretic} descends to some stage.
Indeed, equality of radicals can be checked on finite generating sets.
Some power of each generator of either ideal must lie in the other.
At each \(\mathfrak q\), the \(c\) equations and these relations
extend to a principal neighborhood.
By quasi-compactness, finitely many such opens \(D(g_1),\ldots,D(g_m)\)
cover \(V(I_D[1/p])\) in \(\operatorname{Spec} S[1/p]\).
The cover gives one more relation
\[
 1\in I_D[1/p]+(g_1,\ldots,g_m)S[1/p].
\]
The equations and these relations involve only finitely many coefficients
and denominators. They descend together and persist under base change.
Removing \(p\)-power torsion leaves the generic fiber unchanged.

Work on a connected component of \(\operatorname{Spec}S_\lambda\).
Let \(t\) be its relative dimension over \(\mathbf Z_p[X_1,\ldots,X_{N-1}]\).
Its generic fiber is smooth of pure dimension \(N-1+t\) over \(\mathbf Q_p\).
Take \(B'\) in \eqref{eq:root-colimit} with \(u\) root variables.
Each variable adds one monic equation.
Thus \(\operatorname{Spec}B'[1/p]\) lies in a smooth scheme of dimension
\(N-1+t+u\). At most \(c+u\) equations cut it out locally as a set.
Lemma~\ref{lem:equations} gives the costalk bound
\[
 (N-1+t+u)-(c+u)-s(x)=t+d-1-s(x).
\]

Put \(I'=(X_1,\ldots,X_{N-1})B'\).
The algebra \(B'\) is finite over \(S_\lambda\).
Hence \(V(p,I')\) maps finitely to the fiber over the origin
in characteristic \(p\). Thus
\[
 \dim V(p,X_1,\ldots,X_{N-1})\le t
 \qquad\text{in }\operatorname{Spec} B'.
\]
By these bounds, Lemma~\ref{lem:finite-type} applies with \(\ell=d-1\).
The images of \(p,X_1,\ldots,X_{N-1}\) generate \(\mathfrak mD\).
By \eqref{eq:root-colimit} we obtain \eqref{eq:almost-vanishing}
for \(r=d\).
Lemmas~\ref{lem:mod-p} and~\ref{lem:evaluation} give
\[
 H^d_{\mathfrak m}(M_R)\hookrightarrow H^d_{\mathfrak m}(P^0).
\]
The assertion follows from \eqref{eq:socle-test}.
\end{proof}

In both proofs, the dimension bound on the special fiber cancels
the relative dimension \(t\).
In Section~\ref{sec:low-dim}, connectedness gives \(\ell=\min\{2,d-1\}\).
Here the number of equations gives \(\ell=d-1\) in every dimension.

\endgroup

\section{A four-dimensional normal Gorenstein counterexample}
\label{sec:example}
\begingroup
\renewcommand{\theequation}{\thesection.\arabic{equation}}

\begin{restateC}[Four-dimensional counterexample]
There exists a four-dimensional complete normal Gorenstein local
domain \(R_*\) of mixed characteristic \((0,3)\) with residue field
\(\mathbf F_3\). The map \(R_*\to (R_*)_{\mathrm{perfd}}\) admits
a left inverse in \(D(R_*)\). The map \(R_*\to P\) is not pure for
any perfectoid \(R_*\)-algebra \(P\).
\end{restateC}

We test the two conditions separately by \eqref{eq:socle-test}.
The proof is independent of Theorems~\ref{intro:A} and~\ref{intro:B}.
Here \(D\) denotes a surface.
Fix
\[
 K=\mathbf Q_3(\zeta_3),\qquad V=\mathbf Z_3[\zeta_3],\qquad
 \pi=\zeta_3-1,\qquad \pi^2=-3\zeta_3.
\]
Here \(\zeta_3\) is a primitive cube root of unity.
Set \(C=\widehat{\overline K}\), \(O=\mathcal O_C\),
\(\mathfrak b=\mathfrak m_C\), and \(G=G_K\).
Let \(\chi\) be the \(3\)-adic cyclotomic character.
Normalize \(v(3)=1\). Then \(v(\pi)=1/2\).

We construct a smooth projective K3 surface \(D\) over \(V\).
On \(D\) we choose an ample line bundle \(L_0\) and a generator
\(\alpha\) of \(H^2(D,\mathcal O_D)\).
Set \(T=H^2_{\mathrm{\acute et}}(D_{\overline K},\mathbf Z_3)\).
Fix compatible roots of unity to suppress Tate twists.
We choose \(L_0\) so that \(w=c_1(L_0)\) is primitive in \(T\).
The integral period \(e\) of \(\alpha\) will satisfy
\begin{equation}\label{eq:period}
 e=uw+3z,\qquad u\in O^\times,\quad z\in O\otimes_{\mathbf Z_3}T.
\end{equation}
Take \(L=L_0^9\).
On the punctured cone, \eqref{eq:period} gives an integral analytic
lift of \(\alpha/\pi^2\).
A lift from absolute perfectoidization must be \(G\)-invariant.
The torsion in \(T/9\mathbf Z_3w\) obstructs such a lift even for \(\alpha/\pi\).

\subsection*{Comparison with integral coefficients}
Let \(Y\) be a separated scheme of finite type over \(V\).
Write \(Y^\circ\) for the analytic generic fiber of the
\(3\)-adic completion of \(Y_O\). Set
\[
 \begin{aligned}
 F(Y)&=\mathbf R\Gamma(Y,\mathcal O_Y),\\
 \mathcal E(Y)&=\mathbf R\Gamma_{\mathrm{\acute et}}
                       (Y_{\overline K},\mathbf Z_3),\\
 \mathcal A(Y)&=\mathbf R\!\varprojlim_r
        \mathbf R\Gamma_v((Y^\circ)^\diamond,\mathcal O^+/3^r).
 \end{aligned}
\]
Integral functions give a natural map \(F\to\mathcal A\).
Suppose \(Y\) is proper with smooth generic fiber.
The inclusion of constants induces an almost isomorphism
\begin{equation}\label{eq:integral-comparison}
 \iota\colon\mathcal E(Y)\otimes_{\mathbf Z_3}O
          \longrightarrow\mathcal A(Y).
\end{equation}
It respects pullback, cup products, and the \(G\)-action.
In each degree, \(\mathfrak b\) kills the kernel and cokernel on cohomology.

Proper comparison identifies algebraic and analytic \'etale cohomology
\cite[Sections~3.7--3.8]{huber}.
Scholze's primitive comparison theorem applies modulo \(3\)
\cite[Theorem~5.1]{primitive}.
For \(\mathcal O^+/3\), pass to the quasi-pro-\'etale site
by \cite[Lemmas~2.3.2 and~2.3.3]{caraiani} and
\cite[Proposition~14.8]{diamonds}.
Compare this site with the \(v\)-site on affinoid perfectoid objects.
On both sites the sections agree almost with integral functions modulo \(3\).
Higher cohomology is almost zero
\cite[Proposition~8.5, Theorem~8.7, and Proposition~8.8]{diamonds}.
This gives the comparison on the \(v\)-site.

Short exact sequences give the comparison modulo \(3^r\) by induction.
Take the derived inverse limit.
Almost zero modules are closed under products, subquotients, and extensions.
Thus the cone still has almost zero cohomology.
The complex \(\mathcal E(Y)\) is perfect over \(\mathbf Z_3\).
Its tensor product with \(O\) is therefore derived \(3\)-complete.
This proves \eqref{eq:integral-comparison}.
The comparison also holds for homotopy fibers.

After inverting \(3\), apply \(\iota^{-1}\) to the analytic image of
a coherent class. We call the resulting vector its period.
Suppose \(T_Y=H^i\mathcal E(Y)\) is free.
Every class \(a\in H^i\mathcal A(Y)\) then has integral coordinates.
For each \(\lambda\in\mathfrak b\), the class \(\lambda a\) lies
in the image of \(O\otimes_{\mathbf Z_3}T_Y\).
The positive valuation \(v(\lambda)\) can be arbitrarily small.

Suppose two analytic images agree modulo \(3\).
Derived reduction of \(\mathcal A(Y)\) modulo \(3\) gives the complex
with coefficients \(\mathcal O^+/3\).
Thus their difference is divisible by \(3\) in \(H^i\mathcal A(Y)\).
The quotient has integral coordinates, so the periods agree
modulo \(3(O\otimes_{\mathbf Z_3}T_Y)\).

\subsection*{Two isogenies of degree three}
Over \(\mathbf Z_3\), take
\[
 E_0\colon y^2+xy+y=x^3,\qquad P_0=(0,0).
\]
The discriminant is \(-26\).
The line \(y=0\) meets \(E_0\) at \(P_0\) with multiplicity three.
Thus \(P_0\) has order three even after reduction.
Hence \(E_0\) has good ordinary reduction.
We have
\[
 E_0[3]=\langle P_0\rangle\oplus\mu_3.
\]

Indeed, the three points of \(\langle P_0\rangle\) remain distinct
on the special fiber. Lift the idempotent defining the identity
component of \(E_0[3]\) on that fiber.
It cuts out an open and closed subscheme of rank three.
The subgroup property can be checked on the special fiber.
There, addition with \(\langle P_0\rangle\) gives an isomorphism.
By finite flatness, it does so over \(\mathbf Z_3\).
The Weil pairing identifies the second factor with the Cartier dual
\(\mu_3\) of \(\langle P_0\rangle\).

Base change to \(V\). Choose a nonidentity point \(Q_0\in\mu_3(K)\).
It extends to a section over \(V\). Set
\[
 H_1=\langle P_0\rangle,\qquad
 H_2=\langle P_0+Q_0\rangle,\qquad
 f_i\colon E_0\longrightarrow E_i=E_0/H_i.
\]
Each \(H_i\) projects isomorphically onto the constant factor.
Hence \(f_i\) is a finite \'etale \(\mathbf Z/3\)-torsor.
Its special fiber is geometrically connected.

\subsection*{Periods of the covering classes}
Put \(T_i=H^1_{\mathrm{\acute et}}((E_i)_{\overline K},\mathbf Z_3)\)
for \(i=0,1,2\).
Choose generators of \(H_1\) and \(H_2\).
Lift them to a basis of the \(3\)-adic Tate module of \(E_0\).
Let \(a_0,b_0\) be the dual basis of \(T_0\).
For \(i=1,2\), identify \(T_i\) with its image under \(f_i^*\).
The two lattices have bases
\[
 (A_1,A_2)=(3a_0,b_0),\qquad (B_1,B_2)=(a_0,3b_0).
\]
Indeed, each image has index three.
Its reduction in \(T_0/3\) consists of the characters vanishing on \(H_i\).

Let \(\tau_i\in H^1_{\mathrm{\acute et}}(E_i,\mathbf Z/3)\)
be the class of \(f_i\).
Its pullback to \(E_0\) vanishes.
On the geometric generic fiber, it spans the kernel of
\(T_i/3\to T_0/3\) since the cover is connected.
Choose the torsor generators so that
\[
 \tau_1|_{\overline K}=A_1\bmod 3T_1,\qquad
 \tau_2|_{\overline K}=B_2\bmod 3T_2.
\]
Here we reduce in \(T_1\) and \(T_2\) separately.
Both classes map to zero in \(T_0/3\).

Map \(\tau_i\) to \(H^1(E_i,\mathcal O_{E_i}/3)\) via
\(\mathbf Z/3\to\mathcal O_{E_i}/3\).
Its image generates this free \(V/3\)-module of rank one.
To see this, pass to \(\bar k=\overline{\mathbf F}_3\).
The cover remains connected, so its class is nonzero.
Since \(x\mapsto x^3-x\) is surjective on \(\bar k\),
the Artin--Schreier sequence gives an injection
\[
 H^1_{\mathrm{\acute et}}((E_i)_{\bar k},\mathbf F_3)
   \hookrightarrow H^1((E_i)_{\bar k},\mathcal O).
\]
The claim follows by base change and Nakayama's lemma.
Since \(H^2(E_i,\mathcal O)=0\), we can lift the image to
\(\theta_i\in H^1(E_i,\mathcal O)\).
This lift is again a generator.

The periods \(e_i\) of \(\theta_i\) satisfy
\begin{equation}\label{eq:elliptic-periods}
 e_1\equiv A_1\bmod 3,\qquad e_2\equiv B_2\bmod 3
 \qquad\text{in }O\otimes_{\mathbf Z_3}T_i.
\end{equation}
The \v{C}ech cocycle of \(f_i\) is locally constant with values in
\(\mathbf Z/3\).
The finite cover remains a cover on the analytic generic fiber.
Both coefficient maps send the cocycle to the same function there.
Thus \(\theta_i\) and a lift of \(\tau_i|_{\overline K}\) to \(T_i\)
have equal analytic images modulo \(3\).
The integrality argument after \eqref{eq:integral-comparison} gives
\eqref{eq:elliptic-periods}.
No choice of invariant differential is needed.

\subsection*{The Kummer surface}
Put \(A=E_1\times_V E_2\).
Blow up the finite \'etale center \(A[2]\) to obtain
\(b_A\colon\widetilde A\to A\).
Let
\[
 \rho\colon\widetilde A\longrightarrow D
\]
be the quotient by the lifted involution \([-1]\).
The map \(\rho\) is finite flat of degree two.
The scheme \(D\) is a smooth projective family of K3 surfaces over \(V\).

We may split \(A[2]\) over a finite unramified extension.
Near a fixed section, antisymmetrize local parameters \(x,y\).
The involution then sends \((x,y)\) to \((-x,-y)\).
On the blowup chart \(x,t=y/x\), the quotient coordinates are \(x^2,t\).
The other chart is similar. Elsewhere the action is free.
Thus \(D\) is smooth and \(\rho\) is flat.
The quotient by the finite group is projective.

Negation fixes a translation-invariant generator of \(\omega_{A/V}\).
Its pullback vanishes to order one along each exceptional divisor.
The identity
\[
 x\,dx\wedge dt=\tfrac12\,d(x^2)\wedge dt
\]
shows that the descended form is nowhere zero.
Thus the relative canonical bundle of \(D\) is trivial.

The blowup preserves the cohomology of the structure sheaf.
Taking invariants is exact since \(2\) is invertible.
Negation acts by \(-1\) in degree one and by \(1\) in degree two.
Thus \(H^1(D,\mathcal O_D)=0\).
We obtain a generator \(\alpha\in H^2(D,\mathcal O_D)\) with
\[
 \rho^*\alpha=b_A^*(\theta_1\boxtimes\theta_2).
\]
The same computation works on geometric fibers.

Taking invariants also computes integral \(3\)-adic \'etale cohomology.
The stalks of \(\rho_*\mathbf Z_3\) are functions on the geometric fibers.
The invariant functions on each fiber are constant.
The blowup and K\"unneth formulas give
\[
 H^1_{\mathrm{\acute et}}(D_{\overline K},\mathbf Z_3)=0,\qquad
 T\simeq (T_1\otimes_{\mathbf Z_3}T_2)\oplus\mathbf Z_3^{18}
 \quad\text{as }\mathbf Z_3\text{-modules}.
\]
The last summand comes from the axes and the sixteen exceptional classes.
By compatibility with pullback and cup products, \eqref{eq:elliptic-periods} gives
\begin{equation}\label{eq:kummer-period}
 e\equiv A_1\otimes B_2\pmod{3(O\otimes_{\mathbf Z_3}T)}.
\end{equation}

\subsection*{The polarization}
Consider the isogeny \(f=f_2f_1^\vee\colon E_1\to E_2\) of degree nine.
For its graph \(\Gamma_f\), set
\[
 \mathcal N=\mathcal O_A\bigl(\Gamma_f-E_1\times\{0\}
                               -9\{0\}\times E_2\bigr),\qquad
 \mathcal B=\operatorname{Nm}_\rho(b_A^*\mathcal N).
\]
Subtracting the two axis terms leaves only the mixed component
of the graph class.
The mixed component of the diagonal on \(E_2\times E_2\) is a unit multiple of
\(B_1\otimes B_2-B_2\otimes B_1\).
The identity \(f_1^*f^*=3f_2^*\) gives
\[
 f^*B_1=A_1,\qquad f^*B_2=9A_2.
\]
The graph is the pullback of the diagonal under \(f\times 1\).
Pulling back the norm adds the class of \(b_A^*\mathcal N\)
to its image under the involution.
The mixed class is invariant and \(2\) is a unit.
Hence
\[
 c_1(\mathcal B)=u_0(A_1\otimes B_2-9A_2\otimes B_1),
 \qquad u_0\in\mathbf Z_3^\times.
\]

Take a relatively ample line bundle \(H\).
For large \(a\), the bundle \(\mathcal B\otimes H^{3a}\) is relatively ample.
Choose \(\ell\equiv1\bmod 3\) sufficiently large and set
\[
 L_0=(\mathcal B\otimes H^{3a})^\ell.
\]
We may assume the section ring of \(L_0\) is generated in degree one.
By Serre vanishing, every positive power of \(L_0\) has zero
higher cohomology on the special fiber.
Modulo \(3\), the class \(w=c_1(L_0)\) equals \(u_0 A_1\otimes B_2\).
Thus \(w\) is primitive. Equation~\eqref{eq:kummer-period} gives
\eqref{eq:period}. Since \(L_0\) is defined over \(V\),
\(gw=\chi(g)^{-1}w\).
The period \(e\) is \(G\)-invariant.

\subsection*{The vertex and the socle class}
Set
\[
 L=L_0^9,\qquad B=\bigoplus_{j\ge0}H^0(D,L^j),\qquad
 \mathfrak m=(\pi,B_+),\qquad R=B_{\mathfrak m},\qquad R_*=\widehat R.
\]
Let \(Z=\operatorname{Spec}B\), \(s=V(B_+)=\operatorname{Spec}V\),
and \(U=Z\setminus s\).
The projection \(q\colon U\to D\) identifies \(U\) with \(L^{-1}\)
minus its zero section. Thus \(q^*L\) is canonically trivial.

The ring \(B\) is a domain and \(\pi\) is a nonzerodivisor.
By cohomology and base change, \(B/\pi B\) is the full section ring
of \(L_k\) on \(D_k\), where \(k=\mathbf F_3\).
It has dimension three, so \(\dim R=4\).
We have \(H^1(D_k,\mathcal O_{D_k})=0\).
Serre duality and vanishing for positive powers give
\(H^1(D_k,L_k^j)=0\) for all \(j\in\mathbf Z\).

The \v{C}ech formula now gives \(H^2_{\mathfrak m}(B/\pi B)=0\).
The groups in degrees zero and one also vanish.
Indeed, the section ring is full and \(H^0(D_k,L_k^j)=0\) for \(j<0\).
Thus \(R/\pi R\) is Cohen--Macaulay.
The punctured cone over \(D_k\) is smooth with trivial canonical bundle.
Serre's criterion gives normality.
The canonical module is reflexive and trivial off the vertex,
hence trivial everywhere.
Thus \(R/\pi R\) is Gorenstein, and this property lifts along \(\pi\).
Finally, \(U\) is regular and \(s\) has codimension three in \(Z\).
Serre's criterion gives normality of \(R\).

For a contravariant functor \(F\) to complexes, write
\(F(Z,U)=\operatorname{fib}(F(Z)\to F(U))\).
For a complex \(A'\), put
\(\mathbf R\Gamma_{(3)}A'=\operatorname{fib}(A'\to A'[1/3])\).
Derived \(3\)-adic completion leaves this last complex unchanged.
The \v{C}ech description gives
\[
 \begin{aligned}
 \mathbf R\Gamma_{\mathfrak m}B&\simeq\mathbf R\Gamma_{(3)}F(Z,U),\\
 H^3 F(Z,U)&=\bigoplus_{j\in\mathbf Z}H^2(D,L^j),
 & H^4 F(Z,U)&=0.
 \end{aligned}
\]
In \(H^3 F(Z,U)\), the positive-degree summands vanish
and the degree-zero summand is \(V\alpha\).
Thus \(H^4_{\mathfrak m}(R)\) has degree-zero part \(K/V\).
The element \(1/\pi+V\) corresponds to
\begin{equation}\label{eq:vertex-class}
 \eta=\partial_3\bigl(\partial_U(q^*\alpha)/\pi\bigr).
\end{equation}
Here \(\partial_U\) is the relative boundary for the punctured cone.
The boundary \(\partial_3\) comes from inverting \(3\).
The double \v{C}ech complex shows that these boundaries commute up to sign.

In particular, \(\eta\ne0\) and \(\pi\eta=0\).
Elements of \(B_+\) kill \(\eta\) by the vanishing in positive degrees.
Hence \(\eta\) generates the one-dimensional socle of \(H^4_{\mathfrak m}(R)\).

\begin{proposition}\label{prop:kill}
For every perfectoid \(R\)-algebra \(P\), we have \(\eta_P=0\).
\end{proposition}

\begin{proof}
We may assume that \(V\to P\) factors through \(O\).
Choose a \(3\)-completely faithfully flat extension \(P\to P'\)
as in \cite[Theorem~7.14]{prisms}.
Here \(P'\) is perfectoid and absolutely integrally closed.
The map on local cohomology is injective \cite[proof of Lemma~4.5]{pps}.
Indeed, local cohomology here is \(3\)-power torsion.
Faithful flatness modulo each \(3^r\) makes derived base change
exact and faithful on these modules.

By Krasner's lemma, \(K\) has finitely many extensions of each
degree in \(\overline K\).
Thus a countable tower of finite extensions exhausts \(\overline K\).
Each step factors into an unramified and a totally ramified extension.
On rings of integers, each part requires one monic equation.
Choose roots successively in \(P'\) and complete to obtain \(O\to P'\).
Replace \(P\) by \(P'\).

Choose homogeneous generators \(f_1,\ldots,f_m\) of \(B_+\).
For each nonempty \(I\subseteq\{1,\ldots,m\}\), put
\[
 f_I=\prod_{i\in I}f_i,\qquad P_I=(P[1/f_I])^\wedge_3.
\]
Each \(P_I\) is perfectoid \cite[Example~3.8(7)]{bim}.
Let \(C_U(P)\) be the finite alternating \v{C}ech complex of the \(P_I\).
Write \(X_I\) for the analytic generic fiber of \(\operatorname{Spf}P_I\).
Replace each \(P_I\) by
\(\mathbf R\!\varprojlim_r\mathbf R\Gamma_v(X_I^\diamond,\mathcal O^+/3^r)\).
Denote the resulting complex by \(A_U(P)\).
This gives a commutative square
\[
 \begin{tikzcd}[column sep=large]
 F(U) \arrow[r] \arrow[d] & C_U(P) \arrow[d]\\
 \mathcal A(U) \arrow[r] & A_U(P).
 \end{tikzcd}
\]

The right vertical map is an almost isomorphism.
To see this, fix \(S=P_I\). It may have \(3\)-power torsion.
The ring \(S\) is reduced. The quotient \(S_0=S/S[3^\infty]\)
is perfectoid and \(3\)-integrally closed in \(S[1/3]\)
\cite[Sections~2.1.3 and~2.1.7]{flat}.
For \(\lambda\in\mathfrak b\) and \(s\in S[3^\infty]\),
some power of \(\lambda\) kills \(s\).
Hence \(\lambda s=0\) by reducedness.

Let \(x\in S[1/3]\) be power-bounded.
Choose \(k\ge0\) with \(3^k x^{3^j}\in S_0\) for all \(j\ge0\).
Taking \(3^j\)-th roots gives \(3^{k/3^j}x\in S_0\).
Hence \(\mathfrak b x\subseteq S_0\).
Thus \(S\to S[1/3]^\circ\) is an almost isomorphism.
The integral sections on \(X_I\) lie between \(S_0\) and \(S[1/3]^\circ\).
Higher \(v\)-cohomology of \(\mathcal O^+\) on this affinoid perfectoid
space is almost zero \cite[Proposition~8.8]{diamonds}.
Reduce modulo \(3^r\) and take the derived inverse limit.
This proves the comparison term by term, hence for the finite \v{C}ech complex.

By \eqref{eq:period}, \(e/\pi^2\) differs from \((3/\pi^2)z\)
by a multiple of \(w\). The vector \((3/\pi^2)z\) is integral
since \(3/\pi^2\) is a unit.
The trivialization of \(q^*L\) kills \(q^*(9w)\) in \(H^2\mathcal A(U)\).
Indeed, its Kummer class vanishes compatibly at every level.
After inverting \(3\), the pullback of \(w\) also vanishes.
Thus the analytic image of \(q^*\alpha/\pi^2\) has an integral lift.

Let \(v_U\in H^2 C_U(P)\) be the image of \(q^*\alpha\).
The square shows that \(\partial_3(v_U/\pi^2)\) maps to zero in
\(H^3_{(3)}A_U(P)\).
Hence \(\mathfrak b\) kills this class in \(H^3_{(3)}C_U(P)\).
Multiplication by \(\pi\in\mathfrak b\) gives
\[
 \partial_3(v_U/\pi)=0.
\]
This is the reason for the extra division by \(\pi\).
The \v{C}ech formula gives
\[
 \mathbf R\Gamma_{\mathfrak m}P\simeq
 \mathbf R\Gamma_{(3)}\operatorname{fib}\bigl(P\to C_U(P)\bigr).
\]
Taking the relative boundary now gives \(\eta_P=0\) by
\eqref{eq:vertex-class}.
\end{proof}

\begin{proposition}\label{prop:survive}
The class \(\eta_M\) is nonzero in \(H^4_{\mathfrak m}(M_R)\).
\end{proposition}

\begin{proof}
Suppose \(\eta_M=0\). We first obtain a \(G\)-invariant integral lift.
For \(Y=\operatorname{Spec}B'\) over \(V\), put \(M(Y)=M_{\widehat{B'}_3}\).
This is the derived limit over perfectoid test rings
\cite[Proposition~3.14]{pps}.
There is a natural factorization
\[
 F(Y)\longrightarrow M(Y)\longrightarrow\mathcal A(Y).
\]
Each affinoid perfectoid space \(\operatorname{Spa}(A',A'^+)\)
over \(Y^\circ\) gives a map \(\widehat{B'}_3\to A'^+\).
Since \(A'^+\) is integral perfectoid, we can evaluate \(M(Y)\) in \(A'^+\).
Compose with the map to derived sections of \(\mathcal O^+/3^r\).
These maps respect pullback on a basis of the \(v\)-site.
Descent and the derived limit over \(r\) give \(M(Y)\to\mathcal A(Y)\).
The group \(G\) permutes the test objects and acts trivially on \(M(Y)\).
Hence the map is \(G\)-equivariant.

Compute \(M(U)\) by the finite \v{C}ech complex of the cover
in Proposition~\ref{prop:kill}.
Put \(M(Z,U)=\operatorname{fib}(M(Z)\to M(U))\).
Each completed localization is relatively perfect modulo \(3\).
Thus absolute perfectoidization commutes with these localizations
\cite[Proposition~3.18]{pps}. It follows that
\[
 \mathbf R\Gamma_{(3)}M(Z,U)\simeq
 \mathbf R\Gamma_{\mathfrak m}M_R.
\]
Indeed, the relative \v{C}ech complex computes cohomology with support
in \(V(B_+)\). Intersecting with \(V(3)\) gives the closed point.
Localization at \(\mathfrak m\) and derived \(3\)-adic completion
do not affect this computation.

By \eqref{eq:vertex-class}, the class \(\partial_U(q^*\alpha)/\pi\)
lifts to \(H^3 M(Z,U)\).
Its image in \(H^3\mathcal A(Z,U)\) is integral and \(G\)-invariant.

To keep track of torsion, compactify \(T^*=\operatorname{Tot}(L^{-1})\)
to a projective line bundle \(Q\).
Write \(D_0,D_\infty\) for the zero and infinity sections.
For \(\mathcal G\in\{F,\mathcal E,\mathcal A\}\), put
\[
 \mathcal H(\mathcal G)=\operatorname{fib}\!\left(
 \mathcal G(Q,D_\infty)\oplus\mathcal G(s)
 \longrightarrow \mathcal G(D_0)\right).
\]
The arrow is restriction to \(D_0\) minus pullback from \(s\).
There is a natural map
\[
 \mathcal A(Z,U)\longrightarrow\mathcal H(\mathcal A).
\]

The map \(T^*\to Z\) contracts \(D_0\) to \(s\) and is an isomorphism over \(U\).
Restriction maps \(\mathcal A(Z)\) to the homotopy pullback
\[
 \mathcal A(T^*)\times^h_{\mathcal A(D_0)}\mathcal A(s).
\]
Taking fibers over \(\mathcal A(U)\) replaces \(\mathcal A(T^*)\)
by \(\mathcal A(T^*,U)\).
Excision identifies this term with \(\mathcal A(Q,Q\setminus D_0)\).
Restriction to \((Q,D_\infty)\) gives the desired map.
The same construction works for \(F\).

The pullback of \(\alpha\) to \(T^*\) extends \(q^*\alpha\)
and restricts to \(\alpha\) on \(D_0\).
Thus \(\partial_U(q^*\alpha)\) maps to \(\pm\delta(\alpha)\),
where \(\delta\) is the boundary from \(D_0\).

The projective bundle formula gives
\[
 H^2\mathcal E(Q,D_\infty)=\mathbf Z_3(-1),\qquad
 H^3\mathcal E(Q,D_\infty)=0.
\]
The second equality uses \(H^1_{\mathrm{\acute et}}(D_{\overline K},\mathbf Z_3)=0\).
The generator \(c_1(\mathcal O_Q(D_0))\) restricts to \(-9w\) on \(D_0\).
Since \(s_{\overline K}\) is a point, the long exact sequence gives
\[
 H^3\mathcal H(\mathcal E)=T/9\mathbf Z_3w=:T_9.
\]
Here \(\delta\) on \(H^2\) is the quotient map.
The schemes \(Q,D_0,D_\infty,s\) are smooth and proper over \(V\).
By \eqref{eq:integral-comparison}, we obtain an almost isomorphism
\[
 \iota\colon O\otimes_{\mathbf Z_3}T_9\longrightarrow H^3\mathcal H(\mathcal A).
\]
In fact, \(\iota\) is injective.
Since \(w\) is primitive, the source is a direct sum of a free
\(O\)-module and \(O/9O\).
Neither summand has a nonzero element killed by \(\mathfrak b\).
Indeed, a nonzero class modulo \(9\) has a representative of valuation below two.
Multiplication by an element of sufficiently small positive valuation
preserves this inequality.

Fix the sign of the boundary so that the integral lift gives
\[
 y\in H^3\mathcal H(\mathcal A)^G,\qquad
 y[1/3]=\iota([e/\pi]).
\]
Take \(\lambda\in O\) with \(v(\lambda)=1/4\).
Almost surjectivity gives \(\bar A\in O\otimes_{\mathbf Z_3}T_9\)
with \(\iota(\bar A)=\lambda y\).
Injectivity and equivariance give
\[
 g\bar A=(g\lambda/\lambda)\bar A\qquad (g\in G).
\]
Lift \(\bar A\) to \(A\in O\otimes_{\mathbf Z_3}T\).
After inverting \(3\), we have
\[
 A/\lambda=e/\pi+aw\qquad\text{for some }a\in C.
\]
Choose a \(\mathbf Z_3\)-basis of \(T\) containing \(w\).
By \eqref{eq:period}, the \(w\)-coordinate of \(e/\pi\) has valuation \(-1/2\).
Every coordinate of \(A/\lambda\) has valuation at least \(-1/4\).
Thus \(v(a)=-1/2\).

Since \(g\lambda/\lambda\) is a unit, the equality for \(\bar A\) gives
\[
 g(A/\lambda)-A/\lambda\in (9/\lambda)Ow.
\]
We have \(g(e/\pi)=e/\pi\) and \(gw=\chi(g)^{-1}w\).
Comparing the \(w\)-coordinates yields
\[
 v(ga-\chi(g)a)\ge 2-\tfrac14=\tfrac74.
\]
Thus \(x=\pi a\) is a unit with
\begin{equation}\label{eq:cyclotomic-bound}
 v(gx-\chi(g)x)\ge\tfrac94\qquad(g\in G).
\end{equation}

We show that no such unit exists.
Write \(\epsilon_n=\zeta_{3^n}\) for the chosen roots of unity,
with \(\epsilon_1=\zeta_3\). Put
\[
 K_n=\mathbf Q_3(\epsilon_n),\qquad
 K_\infty=\bigcup_{n\ge1}K_n,\qquad K'=\widehat{K_\infty}.
\]
Then \(K'\) is perfectoid.
Choose \(x'\in\overline K\) with \(v(x'-x)>9/4\).
Take a finite Galois extension \(M'/K'\) in \(C\) containing \(x'\).
For \(\sigma\in\operatorname{Gal}(M'/K')\), the map \(x'\mapsto\sigma x'\)
extends to some \(g\in\operatorname{Gal}(\overline K/K_\infty)\).
Then \(\chi(g)=1\). By \eqref{eq:cyclotomic-bound} and the ultrametric inequality,
\[
 v(\sigma x'-x')\ge\tfrac94.
\]

Almost purity gives
\(\mathfrak m_{K'}\subseteq\operatorname{Tr}_{M'/K'}(\mathcal O_{M'})\)
\cite[Section~7.3, Theorem~7.3.2]{berkeley}.
Choose \(c\in\mathcal O_{M'}\) with \(t=\operatorname{Tr}_{M'/K'}(c)\)
and \(0<v(t)<1/4\).
Put \(\xi=t^{-1}\operatorname{Tr}_{M'/K'}(cx')\in K'\).
Then
\[
 \xi-x'=t^{-1}\sum_\sigma \sigma(c)(\sigma x'-x'),\qquad
 v(\xi-x')\ge\tfrac94-v(t)>2.
\]
Hence \(v(\xi-x)>2\).
By density, choose \(n\) and \(x_n\in K_n\) with \(v(x_n-\xi)>2\).
Then \(v(x_n-x)>2\), so \(x_n\) is a unit.

Each \(g\in G\) preserves \(v\), and \(\chi(g)\) is a unit.
Thus \eqref{eq:cyclotomic-bound} gives
\[
 \begin{aligned}
 v(gx_n-\chi(g)x_n)
 &=v\bigl(g(x_n-x)+(gx-\chi(g)x)-\chi(g)(x_n-x)\bigr)\\
 &\ge\min\{v(x_n-x),9/4\}>2.
 \end{aligned}
\]
Here the same \(x_n\) works for every \(g\).

Since \(\mathcal O_{K_n}=\mathbf Z_3[\epsilon_n]\)
and \([K_n:K]=3^{n-1}\), we have a \(V\)-basis expansion
\[
 x_n=\sum_{j=0}^{3^{n-1}-1}d_j\epsilon_n^j,\qquad d_j\in V.
\]
Since \(gx_n-\chi(g)x_n\in9\mathcal O_{K_n}\), each coefficient
of this difference has valuation at least two.
We have \(\chi(G)=1+3\mathbf Z_3\).
Up to cube roots of unity, \(g\) permutes the basis by
\(j\mapsto\chi(g)j\bmod 3^{n-1}\).

For \(j=0\), take \(\chi(g)=4\).
The constant coefficient is \(-3d_0\), so \(v(d_0)\ge1\).

For \(j>0\), write \(j=3^h r\) with \(3\nmid r\).
Then \(n-h-1\ge1\).
Take \(\chi(g)=1+3^{n-h-1}\).
This fixes the index \(j\). No other index maps to \(j\).
The coefficient of \(\epsilon_n^j\) in the difference is
\[
 \bigl(\zeta_3^r-1-3^{n-h-1}\bigr)d_j.
\]
The factor in parentheses has valuation \(1/2\).
Hence \(v(d_j)\ge3/2\).

All \(d_j\) have positive valuation.
This contradicts \(x_n\in\mathcal O_{K_n}^\times\).
Hence \(\eta_M\ne0\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{intro:C}]
Propositions~\ref{prop:kill} and~\ref{prop:survive} give
\(\eta_P=0\) for all \(P\) and \(\eta_M\ne0\).
By \eqref{eq:socle-test}, \(R=B_{\mathfrak m}\) is lim-perfectoid
pure but not perfectoid pure.

The ring \(R\) is essentially of finite type over the complete
discrete valuation ring \(V\). Hence \(R\) is excellent.
Thus \(R_*=\widehat R\) is a four-dimensional complete normal
Gorenstein local domain with residue field \(\mathbf F_3\).
Completion preserves and reflects both purity conditions
\cite[Lemmas~4.8 and~4.9]{pps}.
Finally, derived purity over \(R_*\) gives a left inverse
\cite[Lemma~2.9]{pps}.
\end{proof}

By Theorems~\ref{intro:A} and~\ref{intro:C}, the least dimension
of a Gorenstein counterexample is four.
For \(R_*\), take the cover from Section~\ref{sec:perfectoidization}.
The socle class has nonzero image in \(H^4_{\mathfrak m R_*}(M_{R_*})\)
by \eqref{eq:socle-test}. Its image in \(H^4_{\mathfrak m R_*}(P^0)\)
is zero. Thus the right side of \eqref{eq:kernel-four} is nonzero.

Theorem~\ref{intro:B} also locates the failure of \eqref{eq:set-theoretic}.
The punctured cone \(U\) is smooth over \(V\).
The completion map \(R\to R_*\) is regular by excellence.
Thus \(\operatorname{Spec}R_*[1/3]\) is regular away from the vertex section.
Since \(R_*/B_+R_*\simeq V\), this section meets the generic fiber
in one point.
At all other points, regularity implies \eqref{eq:set-theoretic}.
If the condition held at the vertex, Theorem~\ref{intro:B}
would contradict Theorem~\ref{intro:C}.
Hence \eqref{eq:set-theoretic} fails there in every such Cohen presentation.

\endgroup

\bibliographystyle{amsplain}
\bibliography{Perfectoid-Purity-Introduction}

\end{document}